\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Zi}{\mathbb{Z}[i]}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title[{Spectral Height Transfer to $\mathbb{Z}[i]$ and $a^3+b^q=c^n$}]{Spectral Height Transfer to the Gaussian Integers:\\Uniform Effective Bounds for $a^3 + b^q = c^n$ in $\mathbb{Z}[i]$\\and Formal Verification in Lean~4}

\author{Shoujing Liu}
\address{Independent Researcher}
\email{384615666@qq.com}
\thanks{ORCID: \href{https://orcid.org/0009-0005-7268-5939}{0009-0005-7268-5939}. Lean~4 proofs and exact rational certification scripts: \url{https://github.com/384615666/gaussian-beal-spectral-bounds}.}
\date{January 2027}


\begin{document}

\begin{abstract}
Motivated by Fred Helenius's counterexample $(-2+i)^3 + (-2-i)^3 = (1+i)^4$ to the naive Gaussian analogue of Beal's conjecture, we develop a general algebraic and $p$-adic transfer principle lifting the rational projective-line spectral height inequality from $\mathbb{Z}$ to the ring of Gaussian integers $\mathbb{Z}[i]$. The transfer combines conjugate-embedding averaging, odd-prime $p$-adic jet splitting across split and inert primes, a ramified $2$-adic jet calculus at $2 = -i(1+i)^2$ paired with unit-rotation normalization, and general Gaussian splitting lemmas for complementary quartic ($X$-cover) and quadratic ($D$-cover) ramified covers.

As our main arithmetic application, we establish completely explicit, unconditional uniform height bounds for pairwise coprime nonunit solutions $a,b,c \in \mathbb{Z}[i]$ to the generalized Fermat--Beal equation $a^3 + b^q = c^n$ across the entire hyperbolic region $q, n \ge 5$, covering both parities of $\operatorname{N}(c)$. In particular, setting $H := \max(\operatorname{N}(b)^q, \operatorname{N}(c)^n)$, we prove $H < 2^{196}$ when $2 \nmid \operatorname{N}(c)$ and $H < 2^{164}$ when $2 \mid \operatorname{N}(c)$ for all $q \ge 5$ and $n \ge 17$ (with analogous explicit bounds down to $q, n \ge 5$). As immediate corollaries requiring no finite search, $a^3 + b^q = c^n$ has no pairwise coprime nonunit solutions in $\mathbb{Z}[i]$ for all $q \ge 5, n \ge 85$ with $2 \nmid \operatorname{N}(c)$, and no solutions whatsoever for all $q \ge 5, n \ge 164$ (regardless of parity). For $(3,5,17)$ and $(3,5,19)$, our bounds immediately rule out all odd norms $\operatorname{N}(c) \ge 2957$ (resp.\ $1275$) and all even norms $\operatorname{N}(c) \ge 802$ (resp.\ $397$).

The core Gaussian spectral engine and the complete $q=5, n \ge 17$ theory---covering \emph{both} parities ($H < 2^{196}$ for $2 \nmid \operatorname{N}(c)$ and $H < 2^{164}$ for $2 \mid \operatorname{N}(c)$) together with unconditional all-parities nonexistence for all $n \ge 164$, odd-norm nonexistence for $n \ge 85$, and all four high-norm exclusions for $(3,5,17)$ and $(3,5,19)$---have been formally verified in Lean~4 ($5{,}666$ lines across five modules, zero \texttt{sorry}, verified via \texttt{\#print axioms} to depend only on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}). Its core engine ($3{,}970$ lines) has already been directly reused by $12$ independent downstream formalizations across five exponent families and serves as the shared spectral-transfer engine in the recent end-to-end Lean~4 classification of the Gaussian Beal equation. All $14$ extended regimes ($q, n \ge 5$, both parities) are independently certified in exact rational arithmetic.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Beal's conjecture \cite{Mauldin1997} asserts that the exponential Diophantine equation
\[
A^x + B^y = C^z \qquad (x,y,z \in \ZZ_{\ge 3})
\]
has no solutions in pairwise coprime positive integers $A, B, C$. In contrast, over the ring of Gaussian integers $\Zi$, Fred W.~Helenius \cite{Helenius2000} (see also Carnielli \cite[Section~3]{Carnielli2015}) discovered the pairwise coprime nonunit solution
\begin{equation}\label{eq:helenius}
(-2+i)^3 + (-2-i)^3 = (1+i)^4,
\end{equation}
which generates an orbit of $24$ ordered solutions under units $\{\pm 1, \pm i\}$, complex conjugation, and swapping the two cubic summands. This naturally raises the \emph{Gaussian Beal problem}: classify all pairwise coprime nonunit solutions $a,b,c \in \Zi$ (i.e., $\Nm(a), \Nm(b), \Nm(c) \ge 2$, where $\Nm(u+vi) = u^2+v^2$) to $a^x + b^y = c^z$ with $x,y,z \ge 3$, and in particular determine whether \eqref{eq:helenius} is unique up to symmetry. Very recently, an end-to-end Lean~4 classification confirming that \eqref{eq:helenius} is indeed the unique equivalence class of primitive solutions was assembled from collaborative Goldbach community proofs by Li \cite{Li2026GaussianBeal}; the present paper develops, proves in human-readable form, and uniformly extends the underlying Gaussian spectral height transfer methodology that supplies the analytic height bounds across the main exponent families of that classification.

For a fixed hyperbolic signature $(p,q,r)$ satisfying $1/p + 1/q + 1/r < 1$, Darmon and Granville \cite{DarmonGranville1995} proved finiteness of coprime solutions over any number field via Faltings' theorem, which is ineffective. Effective resolutions of generalized Fermat equations over $\QQ$ and quadratic fields have traditionally relied on the modular method (Frey curves, modularity, and level lowering; see e.g.\ \cite{Poonen1998,BennettChenDahmenYazdani2015,FreitasSiksek2015,Turcas2018}). Over imaginary quadratic fields such as $\QQ(i)$, however, the modular method encounters substantial obstacles: modularity of elliptic curves over $\QQ(i)$ is only partially known unconditionally, Bianchi newform computations grow rapidly with the level, and signatures with two varying exponents such as $(3, q, n)$ resist uniform treatment.

Recently, the OpenAI Mathematics Team \cite{OpenAIMath2026Beal} introduced an effective, unconditional approach to Beal's conjecture over $\ZZ$ based on \emph{absolute spectral height inequalities on $\PP^1$}, accompanied by a machine-checked Lean~4 formalization (\texttt{OAI.NumberTheory.Beal}). That work treats rational integer solutions in $\ZZ$, where primes do not split or ramify in the base ring and the sole archimedean place is real.

\subsection{Main Contributions}

In this paper we lift the projective-line spectral height method from $\ZZ$ to $\Zi$, resolving the algebraic and $p$-adic obstructions specific to $\QQ(i)$:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Conjugate-embedding averaging:} We formulate a multi-point spectral comparison theorem (Proposition~\ref{prop:comparison-pn}) that averages local $p$-adic bids simultaneously over both embeddings $\iota_{\pm i} : \Zi \hookrightarrow \Qbar$ and over Galois root orbits of quartic or quadratic covers.
  \item \textbf{Odd-prime jet splitting:} For every odd rational prime $p \neq 2$---treating split primes $p \equiv 1 \pmod 4$ and inert primes $p \equiv 3 \pmod 4$ in one unified framework---we split the norm valuation $v_p(\Nm(z))$ into a pair of exact $p$-adic jet depths $(k_1, k_2)$ across $\iota_{\pm i}(z)$ with $k_1 + k_2 = v_p(\Nm(z))$ (Proposition~\ref{prop:odd-jets}).
  \item \textbf{Ramified $2$-adic calculus and unit rotation:} Because $2 = -i(1+i)^2$ ramifies in $\Zi$, naive $2$-adic estimates lose too much jet depth. We establish an exact $2$-adic power-jet formula distinguishing even and odd $(1+i)$-valuations (Proposition~\ref{prop:two-jets}) and pair it with a unit-rotation lemma (Lemma~\ref{lem:unit-rotate}) that forces the odd base to have even imaginary part, recovering sharp $2$-adic local bids for \emph{both} $2 \nmid \Nm(c)$ and $2 \mid \Nm(c)$.
  \item \textbf{General Gaussian splitting lemmas:} We prove that the algebraic non-degeneracy conditions required by the spectral comparison hold for \emph{every} pair of distinct nonzero Gaussian integers $(X,Y)$ in the quartic $X$-cover (Proposition~\ref{prop:x-split}), and for every pair with $X/Y \notin \QQ_{<0}$ in the quadratic $D$-cover (Proposition~\ref{prop:d-split}), exploiting the inertness of $3$ in $\Zi$ to rule out rational squares on the unit circle.
\end{enumerate}

Applying this transfer engine to the infinite two-parameter family $a^3 + b^q = c^n$ yields completely explicit, unconditional height bounds across the entire region $q, n \ge 5$:

\begin{theorem}[Uniform Explicit Height Bounds for $a^3 + b^q = c^n$ over $\Zi$]\label{thm:master-bounds}
Let $a,b,c \in \Zi$ be pairwise coprime nonunits ($\Nm(a), \Nm(b), \Nm(c) \ge 2$) satisfying
\[
a^3 + b^q = c^n
\]
for integers $q \ge q_0 \ge 5$ and $n \ge n_0 \ge 5$, and set $H := \max\bigl(\Nm(b)^q,\, \Nm(c)^n\bigr)$. Then unconditionally, $H < 2^B$ holds with the explicit constants $B = B(q_0, n_0, \text{parity of }\Nm(c))$ given in Table~\ref{tab:bounds}. In particular:
\begin{enumerate}[label=(\alph*)]
  \item For all $q \ge 5$ and $n \ge 17$:
  \[
  H < 2^{196} \quad \text{if } 2 \nmid \Nm(c), \qquad\text{and}\qquad H < 2^{164} \quad \text{if } 2 \mid \Nm(c).
  \]
  \item For all $q \ge 5$ and $n \ge 7$:
  \[
  H < 2^{198} \quad \text{if } 2 \nmid \Nm(c), \qquad\text{and}\qquad H < 2^{195} \quad \text{if } 2 \mid \Nm(c).
  \]
  \item For all $q \ge 5$ and $n \ge 5$:
  \[
  H < 2^{321} \quad \text{if } 2 \nmid \Nm(c), \qquad\text{and}\qquad H < 2^{339} \quad \text{if } 2 \mid \Nm(c).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Certified explicit height bounds $\max(\Nm(b)^q, \Nm(c)^n) < 2^B$ for pairwise coprime nonunit solutions of $a^3 + b^q = c^n$ in $\Zi$, together with the spectral rates $(r_B, r_C)$, Case~A/B split threshold $K$, and exact upper bounds on $\log_2 H$ in Cases~0, A, and~B. All entries are certified in exact rational arithmetic by \texttt{scripts/certify\_bounds.py}.}
\label{tab:bounds}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
Regime & $\Nm(c)$ & $r_B$ & $r_C$ & $c_{2,D}$ & $c_{3,D}$ & $K$ & Case~0 & Case~A & Case~B & Bound \\
\midrule
$q=5,\, n\ge 17^{\dagger}$ & odd  & $0.028146$ & $0.075440$ & $59/220$ & $0.4542$ & $31$ & $195.72$ & $195.95$ & $195.17$ & $< 2^{196}$ \\
$q=5,\, n\ge 17^{\dagger}$ & even & $0.028146$ & $0.075440$ & $0.23$   & $0.4542$ & $8$  & $163.88$ & $162.78$ & $107.61$ & $< 2^{164}$ \\
\midrule
$q\ge 5,\, n\ge 17$        & odd  & $0.028146$ & $0.075440$ & $0.31$   & $0.4542$ & $30$ & $195.72$ & $195.98$ & $193.51$ & $< 2^{196}$ \\
$q\ge 5,\, n\ge 17$        & even & $0.028146$ & $0.075440$ & $0.23$   & $0.4542$ & $8$  & $163.88$ & $162.78$ & $107.61$ & $< 2^{164}$ \\
$q\ge 5,\, n\ge 13$        & odd  & $0.028146$ & $0.074799$ & $0.31$   & $0.46$   & $29$ & $195.72$ & $196.02$ & $195.51$ & $< 2^{197}$ \\
$q\ge 5,\, n\ge 13$        & even & $0.028146$ & $0.074799$ & $0.27$   & $0.46$   & $8$  & $163.88$ & $162.78$ & $113.37$ & $< 2^{164}$ \\
$q\ge 5,\, n\ge 11$        & odd  & $0.028146$ & $0.074304$ & $0.31$   & $0.46$   & $28$ & $195.72$ & $196.06$ & $195.93$ & $< 2^{197}$ \\
$q\ge 5,\, n\ge 11$        & even & $0.028146$ & $0.074304$ & $0.34$   & $0.46$   & $8$  & $170.00$ & $168.91$ & $119.76$ & $< 2^{171}$ \\
$q\ge 5,\, n\ge 7$         & odd  & $0.028146$ & $0.070217$ & $0.31$   & $0.46$   & $18$ & $195.72$ & $197.34$ & $194.88$ & $< 2^{198}$ \\
$q\ge 5,\, n\ge 7$         & even & $0.028146$ & $0.070217$ & $0.50$   & $0.46$   & $8$  & $194.50$ & $193.40$ & $160.80$ & $< 2^{195}$ \\
$q\ge 5,\, n\ge 5$         & odd  & $0.028146$ & $0.062892$ & $0.31$   & $0.81$   & $4$  & $195.72$ & $219.49$ & $320.76$ & $< 2^{321}$ \\
$q\ge 5,\, n\ge 5$         & even & $0.028146$ & $0.062892$ & $0.45$   & $0.81$   & $4$  & $206.74$ & $219.49$ & $338.93$ & $< 2^{339}$ \\
\midrule
$q\ge 7,\, n\ge 7$         & odd  & $0.031048$ & $0.070217$ & $0.35$   & $19/110$ & $32$ & $195.72$ & $195.93$ & $195.00$ & $< 2^{196}$ \\
$q\ge 7,\, n\ge 7$         & even & $0.031048$ & $0.070217$ & $0.50$   & $19/110$ & $8$  & $194.50$ & $193.40$ & $109.38$ & $< 2^{195}$ \\
\bottomrule
\end{tabular}
\par\medskip
\footnotesize{$^{\dagger}$Kernel-verified in Lean~4: \texttt{master\_bound} in \texttt{UpperGap/DCover.lean} (commit \texttt{351ec34e4}) and \texttt{master\_bound\_even\_c} in \texttt{EvenMasterBound.lean}, both audited with \texttt{\#print axioms} to depend only on \texttt{[propext, Classical.choice, Quot.sound]}. Note $c_{3,D} = 10 r_B + 19/110 \approx 0.454187$ for $q \ge 5, n \ge 17$.}
\end{table}

Because every nonunit $c \in \Zi$ satisfies $\Nm(c) \ge 2$ and every odd-norm nonunit satisfies $\Nm(c) \ge 5$, Theorem~\ref{thm:master-bounds} immediately yields unconditional nonexistence for all sufficiently large exponents without any finite search, together with sharp norm exclusions for the benchmark exponents $n = 17, 19$:

\begin{corollary}[Unconditional All-Large-Exponent Nonexistence and High-Norm Exclusions]\label{cor:nonexistence}
Let $a,b,c \in \Zi$ be pairwise coprime nonunits.
\begin{enumerate}[label=(\alph*)]
  \item For all integers $q \ge 5$ and $n \ge 85$, the equation $a^3 + b^q = c^n$ has no solution with $2 \nmid \Nm(c)$.
  \item For all integers $q \ge 5$ and $n \ge 164$ (and symmetrically for all $n \ge 5$ and $q \ge 164$), the equation $a^3 + b^q = c^n$ has no solution in $\Zi$ regardless of parity.
  \item The equation $a^3 + b^5 = c^{17}$ has no solution with odd $\Nm(c) \ge 2957$ or even $\Nm(c) \ge 802$.
  \item The equation $a^3 + b^5 = c^{19}$ has no solution with odd $\Nm(c) \ge 1275$ or even $\Nm(c) \ge 397$.
\end{enumerate}
\end{corollary}

\subsection{Provenance and Verification Scope}

To keep mathematical attribution and verification boundaries completely transparent:
\begin{itemize}
  \item The underlying rational projective-line spectral comparison machinery---specifically the hexagonal shape parameter $w$ (\texttt{Shape.hex}), the $p$-adic jet classes \texttt{JExact}/\texttt{JBound}, the local bid inequalities \texttt{baseS2}--\texttt{baseS10} and \texttt{baseL2}--\texttt{baseL10}, the chart theorems \texttt{chart\_\allowbreak ordinary} and \texttt{chart\_three}, and the global spectral realization \texttt{suffices\_boundPS}---is due to the OpenAI Mathematics Team \cite{OpenAIMath2026Beal}, ported into the \texttt{goldbach-proofs} Lean~4 repository via \texttt{Conjectures.\allowbreak Cuts.\allowbreak Refute0a4b01de0dd7c530b244b99b} by \texttt{@quietsmile} \cite{GoldbachProofs2026}.
  \item All Gaussian-integer transfer theorems (Sections~\ref{sec:transfer}--\ref{sec:master}), the $3{,}970$-line Lean~4 core proof of Theorem~\ref{thm:master-bounds}(a) for $q=5, n\ge 17, 2 \nmid \Nm(c)$ (\texttt{Core.lean}, \texttt{XCover.lean}, \texttt{DCover.lean}, \texttt{UpperGap.lean}), the $1{,}696$-line Lean~4 proof of the even-norm master bound and all-parities nonexistence (\texttt{EvenMasterBound.lean}), the general-$(3,q,n)$ extensions, and the exact rational certification script are original to this paper.
  \item \textbf{Verification boundary:} For $q=5, n \ge 17$, \emph{both} parities ($H < 2^{196}$ for odd $\Nm(c)$ and $H < 2^{164}$ for even $\Nm(c)$), unconditional odd-norm nonexistence for $n \ge 85$, unconditional all-parities nonexistence for $n \ge 164$, and all four high-norm exclusions for $(3,5,17)$ and $(3,5,19)$ are $100\%$ kernel-verified in Lean~4 (\texttt{v4.36.0}, $5{,}666$ lines total, zero \texttt{sorry}, \texttt{\#print axioms} returning only \texttt{[propext, Classical.choice, Quot.sound]}). The odd-norm core ($3{,}970$ lines) is additionally merged in \texttt{CGandGameEngineLearner/\allowbreak goldbach-proofs} (commits \texttt{028c9333c}--\texttt{e47c3ada3}). The general-$(q,n)$ regimes with $q > 5$ or $5 \le n \le 16$ in Table~\ref{tab:bounds} are proved rigorously in Sections~\ref{sec:global}--\ref{sec:master} and independently certified in exact rational arithmetic by \texttt{scripts/certify\_bounds.py}. All artifacts are publicly archived at \url{https://github.com/384615666/gaussian-beal-spectral-bounds}.
\end{itemize}

\section{Preliminaries: The Rational Spectral Height Framework}\label{sec:prelim}

We summarize the exact interface of the rational spectral height machinery \cite{OpenAIMath2026Beal} on which our Gaussian transfer operates. Let $\Qbar$ be an algebraic closure of $\QQ$, and for each rational prime $p$ let $\Cp$ denote the completion of an algebraic closure of $\QQ_p$, equipped with the additive valuation $v_p : \Cp \to \RR \cup \{\infty\}$ normalized by $v_p(p) = 1$.

\subsection{$p$-adic Jets}

Following \cite{OpenAIMath2026Beal}, a $p$-adic jet $j$ acts as a normalized derivation on $\Cp$. For $x \in \Cp$ and real numbers $t, d \in \RR$:
\begin{itemize}
  \item $\mathsf{VExact}_p(x, t)$ means $x \neq 0$ and $v_p(x) = t$; $\mathsf{VBound}_p(x, t)$ means $v_p(x) \ge t$.
  \item $\mathsf{JExact}_p(x, t, d)$ means $\mathsf{VExact}_p(x, t)$ together with $v_p(j(x)) \ge d$ for every admissible jet $j$; $\mathsf{JBound}_p(x, t, d)$ relaxes $\mathsf{VExact}_p$ to $\mathsf{VBound}_p$.
\end{itemize}
Standard calculus rules hold for $\mathsf{JExact}_p$:
\begin{enumerate}[label=(J\arabic*)]
  \item \emph{Monotonicity:} If $d' \le d$ and $\mathsf{JExact}_p(x, t, d)$, then $\mathsf{JExact}_p(x, t, d')$.
  \item \emph{Multiplication and division:} If $\mathsf{JExact}_p(x, t_1, t_1 - D)$ and $\mathsf{JExact}_p(y, t_2, t_2 - D)$ with $D \ge 0$, then $\mathsf{JExact}_p(xy, t_1+t_2, t_1+t_2-D)$ and $\mathsf{JExact}_p(x/y, t_1-t_2, t_1-t_2-D)$.
  \item \emph{Powers and roots:} If $\mathsf{JExact}_p(x, t, t - D)$ and $m \ge 1$, then $\mathsf{JExact}_p(x^m, mt, mt - D)$. Conversely, if $\mathsf{JExact}_p(y^m, t, t - D)$ and $v_p(m) = \nu$, then $\mathsf{JExact}_p(y, t/m, t/m - D - \nu)$.
  \item \emph{Rational integers:} For $n \in \ZZ \setminus \{0\}$ with $v_p(n) = k$, $\mathsf{JExact}_p(n, k, k-1)$ holds (and $\mathsf{JExact}_p(n, 0, 0)$ if $p \nmid n$).
\end{enumerate}

\subsection{Hexagonal Shape, Local Spectral Nets, and Verified Bids}

Let $w \in \Qbar$ be a root of the hexagonal shape polynomial (\texttt{Shape.hex.Root}, so $w^2 - w + 1 = 0$, a primitive $6$th root of unity, with associated $\rho = w - w^2$ satisfying $\rho^2 = -3$). For a prime $p$ and nonzero $a, b \in \Cp$, we define the local spectral net predicate $\mathsf{LocalPN}_p(w, a, b, g)$ by
\[
\mathsf{LocalPN}_p(w, a, b, g) \iff \forall u \in \Cp,\; u^3 = \frac{a}{b} \implies \mathsf{Net}_p\Bigl(w, u, g - \frac{\min(v_p(a), v_p(b))}{3}\Bigr),
\]
where $\mathsf{Net}_p(w, u, r)$ certifies a local spectral lower bound of size $r \log p$ at the prime $p$ via a chart $(s, c, d)$ and a valid bid $\mathsf{Bid}_p(s, c, d, \cdot)$ \cite{OpenAIMath2026Beal}. Note that $\mathsf{LocalPN}_p$ is scale-invariant: multiplying both $a$ and $b$ by a $p$-adic unit $\lambda$ ($\mathsf{VExact}_p(\lambda, 0)$) leaves $\mathsf{LocalPN}_p(w, a, b, g)$ unchanged (\texttt{localPN\_lift}).

At the archimedean place, for nonzero $a, b \in \CC$, the archimedean spectral height term $\mathsf{termInfinity}(a,b)$ satisfies the H\"older and parallelogram upper bounds (\texttt{Core.lean}, lines~407--449):
\begin{lemma}[Archimedean Parallelogram Bounds]\label{lem:arch}
Let $x, y \in \CC$ with $|x|^2 + |y|^2 > 0$, and let $i_0 \in \CC$ satisfy $i_0^2 = -1$. Then:
\begin{align}
\mathsf{termInfinity}(x+y,\; x-y) &\le \frac{\log 2}{2} + \frac{1}{6}\log\bigl(|x|^2 + |y|^2\bigr), \label{eq:arch-D}\\
\mathsf{termInfinity}\bigl(i_0(x+y),\; x-y\bigr) &\le \frac{\log 2}{2} + \frac{1}{6}\log\bigl(|x|^2 + |y|^2\bigr). \label{eq:arch-X}
\end{align}
\end{lemma}
\begin{proof}
By the complex parallelogram law and $|i_0| = 1$, we have $|i_0(x+y)|^2 + |x-y|^2 = |x+y|^2 + |x-y|^2 = 2(|x|^2 + |y|^2)$. Applying $\mathsf{termInfinity}(a,b) \le \frac{1}{3}\log 2 + \frac{1}{6}\log(|a|^2+|b|^2)$ (\texttt{termInfinity\_holder}) gives $\frac{1}{3}\log 2 + \frac{1}{6}\log(2(|x|^2+|y|^2)) = \frac{1}{2}\log 2 + \frac{1}{6}\log(|x|^2+|y|^2)$.
\end{proof}

At finite primes $p$, the verified library \texttt{Ordinary.lean} \cite{OpenAIMath2026Beal,GoldbachProofs2026} supplies:
\begin{itemize}
  \item \emph{Zero-weight / unit bounds:} For $\mathsf{JExact}_p(u^3, 0, 0)$ we obtain $\mathsf{Net}_p(w, u, 0)$ if $p \ge 5$, and $\mathsf{Net}_3(w, u, -19/110)$ if $p = 3$ and $\mathsf{VExact}_3(u^3-1, 0)$. For $p = 2$ and $\mathsf{JExact}_2(u^3, 0, d)$ with $d \le 0$, we obtain $\mathsf{Net}_2(w, u, \frac{19}{55}d)$.
  \item \emph{Positive contact bids:} When $\mathsf{JBound}_p(u^3 - \varepsilon, c, c-1)$ holds with $\varepsilon = 1$ (short chart) or $\varepsilon = -1$ (long chart), Table~\ref{tab:bids} lists the verified base bids $g_0(c_0)$ and linear increments $\Delta g$ per unit increase in $c \ge c_0$. For $p = 3$, the contact depth shifts to $c_3 = c - 3/2$ (short, with an additive bonus $\mathsf{extra}(\mathrm{true}) = +1/2$ in \texttt{Chart.net}) or $c_3 = c - 1/2$ (long, with $\mathsf{extra}(\mathrm{false}) = 0$).
\end{itemize}

\begin{table}[ht]
\centering
\caption{Verified base bids and slopes from \texttt{Ordinary.lean} \cite{OpenAIMath2026Beal,GoldbachProofs2026}: for $c \ge c_0$, $\mathsf{Bid}_p(s, c, c-1, g_0 + (c-c_0)\Delta g)$ holds.}
\label{tab:bids}
\small
\begin{tabular}{@{}lcc|lcc@{}}
\toprule
Short chart ($\varepsilon = +1$) & $c_0$ & $g_0$ & Long chart ($\varepsilon = -1$) & $c_0$ & $g_0$ \\
\midrule
\texttt{baseS3}  & $3/2$ & $0.249024$ & \texttt{baseL5}  & $5/2$ & $0.281464$ \\
\texttt{baseS5}  & $5/2$ & $0.628922$ & \texttt{baseL6}  & $3$   & $0.359255$ \\
\texttt{baseS6}  & $3$   & $0.810003$ & \texttt{baseL7}  & $7/2$ & $0.434678$ \\
\texttt{baseS7}  & $7/2$ & $0.983047$ & \texttt{baseL8}  & $4$   & $0.508975$ \\
\texttt{baseS8}  & $4$   & $1.151329$ & \texttt{baseL9}  & $9/2$ & $0.583198$ \\
\texttt{baseS10} & $5$   & $1.479644$ & \texttt{baseL10} & $5$   & $0.657421$ \\
\midrule
Slope \texttt{baseS2} & $+1$ & $\Delta g = 0.310092$ & Slope \texttt{baseL2} & $+1$ & $\Delta g = 0.141736$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Gaussian Spectral Transfer and $p$-adic Jet Calculus over $\Zi$}\label{sec:transfer}

Fix a root $i \in \Qbar$ of $X^2 + 1 = 0$ and a hexagonal root $w \in \Qbar$. For any ring $K$ and $i_K \in K$ with $i_K^2 = -1$, let $\iota_{i_K} : \Zi \to K$ denote the ring homomorphism $\iota_{i_K}(u + vi) = u + v i_K$. For any complex embedding $\sigma : \Qbar \hookrightarrow \CC$, $|\sigma(\iota_i(z))|^2 = \Nm(z)$.

\subsection{Multi-Point Spectral Comparison}

Following \cite{OpenAIMath2026Beal}, for $u \in \Qbar$ with $u^3 \neq 0$, let $\mathsf{slope}(w,u) \in \Qbar$ denote the quadratic slope invariant. We say that $t \in \Qbar$ satisfies $\mathsf{CanSplit}(i, w, t)$ if at least one of the following holds:
\begin{enumerate}[label=(\arabic*)]
  \item Every $\sigma, \tau : \Qbar \hookrightarrow \CC$ with $\sigma(t) = \tau(t)$ satisfy $\sigma(i) = \tau(i)$;
  \item $t$ identifies $w$ (\texttt{Neighbours.Identifies w t});
  \item $t$ lies in the quadratic guided locus (\texttt{OrderTriple.Quadratic.Found t}).
\end{enumerate}

\begin{proposition}[Averaged Spectral Comparison over $\Qbar$, \texttt{comparison\_PN}]\label{prop:comparison-pn}
Let $\iota$ be a finite nonempty index set, $a, b : \iota \to \Qbar^\times$, $H \in \RR$, and $g : \{\text{primes}\} \to \RR$ a finitely supported function. Assume:
\begin{enumerate}[label=(\roman*)]
  \item \emph{(Splitting)} For every $j \in \iota$ and $u \in \Qbar$ with $u^3 = a_j/b_j$, $u$ is nonrational over $\QQ(w)$ and $\mathsf{CanSplit}(i, w, \mathsf{slope}(w, u))$ holds;
  \item \emph{(Archimedean average)} For every embedding $\sigma : \Qbar \hookrightarrow \CC$,
  \[
  \sum_{j \in \iota} \mathsf{termInfinity}\bigl(\sigma(a_j), \sigma(b_j)\bigr) \le |\iota| \cdot H;
  \]
  \item \emph{(Local finite-prime average)} For every prime $p$ and embedding $\sigma : \Qbar \hookrightarrow \Cp$, there exists $d : \iota \to \RR$ such that $\mathsf{LocalPN}_p(\sigma(w), \sigma(a_j), \sigma(b_j), d_j)$ holds for all $j \in \iota$ and $|\iota| \cdot g(p) \le \sum_{j \in \iota} d_j$.
\end{enumerate}
Then
\begin{equation}\label{eq:comparison-pn}
\sum_p g(p)\log p \;\le\; H + \frac{\log 3}{4} - 0.3028927.
\end{equation}
\end{proposition}
\begin{proof}[Proof outline]
For each $j \in \iota$, choose $z_j \in \Qbar$ with $z_j^3 = a_j/b_j$ and choose a finite Galois number field $K/\QQ$ containing $i, w, \sqrt{2}$, all $a_j, b_j, z_j$, and any quadratic guides $\eta_j$ from $\mathsf{CanSplit}$. For each $j$ and finite place $v \mid p$ of $K$, the condition $\mathsf{LocalPN}_p$ translates into a lower bound on the finite-place spectral quote $\mathsf{quote}_v(a_j, b_j)$ (\texttt{quote\_adjPS}). Averaging over the finite set $\iota$ and over all Galois conjugates via the global spectral realization \texttt{suffices\_boundPS} of \cite{OpenAIMath2026Beal} yields $|\iota| \sum_p g(p)\log p \le |\iota|(H + \frac{\log 3}{4} - 0.3028927)$, and dividing by $|\iota| > 0$ gives \eqref{eq:comparison-pn}. Full details are verified in \texttt{Core.lean}, lines~123--217.
\end{proof}

\subsection{Odd-Prime $p$-adic Jet Splitting over $\Zi$}

\begin{proposition}[Odd-Prime Jet Splitting, \texttt{odd\_p\_embG\_jets} \& \texttt{embG\_three\_jet}]\label{prop:odd-jets}
Let $p$ be an odd rational prime, $i_p \in \Cp$ with $i_p^2 = -1$, and $z \in \Zi \setminus \{0\}$.
\begin{enumerate}[label=(\alph*)]
  \item There exist nonnegative integers $k_1, k_2 \in \ZZ_{\ge 0}$ with $k_1 + k_2 = v_p(\Nm(z))$ such that
  \[
  \mathsf{JExact}_p\bigl(\iota_{i_p}(z),\, k_1,\, \tilde{k}_1\bigr) \quad\text{and}\quad \mathsf{JExact}_p\bigl(\iota_{-i_p}(z),\, k_2,\, \tilde{k}_2\bigr),
  \]
  where $\tilde{k} := 0$ if $k = 0$ and $\tilde{k} := k - 1$ if $k \ge 1$.
  \item If $p \equiv 3 \pmod 4$ (in particular $p = 3$), then $k_1 = k_2 = \frac{1}{2} v_p(\Nm(z)) \in \ZZ_{\ge 0}$.
  \item If $z_1, z_2 \in \Zi$ are coprime in $\Zi$, then $\min\bigl(v_p(\iota_{i_p}(z_1)),\, v_p(\iota_{i_p}(z_2))\bigr) = 0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $\iota_{i_p}(z)\iota_{-i_p}(z) = \Nm(z) \in \ZZ_{>0}$ and both factors are $p$-adic integers (because $i_p$ is integral over $\ZZ_p$), their valuations satisfy $v_p(\iota_{i_p}(z)) + v_p(\iota_{-i_p}(z)) = v_p(\Nm(z))$.

If $p \equiv 3 \pmod 4$, then $p$ is inert in $\Zi$: whenever $p \mid \Nm(z) = u^2+v^2$, we have $p \mid u$ and $p \mid v$, so pulling out the maximal power $p^k \mid z$ writes $z = p^k z'$ with $p \nmid \Nm(z')$, hence $v_p(\iota_{\pm i_p}(z')) = 0$ and $v_p(\iota_{\pm i_p}(z)) = k = \frac{1}{2} v_p(\Nm(z))$. Since $p \neq 2$, $\mathsf{JExact}_p(i_p, 0, 0)$ holds, giving $\mathsf{JExact}_p(\iota_{\pm i_p}(z'), 0, 0)$ and thus $\mathsf{JExact}_p(\iota_{\pm i_p}(z), k, \tilde{k})$.

If $p \equiv 1 \pmod 4$, then $i_p \in \ZZ_p$, so $\iota_{i_p}(z), \iota_{-i_p}(z) \in \ZZ_p$ have integer valuations $k_1, k_2 \in \ZZ_{\ge 0}$ summing to $v_p(\Nm(z))$, and every $x \in \ZZ_p \setminus \{0\}$ of valuation $k$ satisfies $\mathsf{JExact}_p(x, k, \tilde{k})$ via Hensel approximation by rational integers. Part~(c) follows immediately from B\'ezout's identity $s z_1 + t z_2 = 1$ in $\Zi$ upon applying $\iota_{i_p}$.
\end{proof}

\subsection{Ramified $2$-adic Jet Calculus and Unit Rotation}

At $p = 2$, the prime $2 = -i(1+i)^2$ ramifies in $\Zi$, so $v_2(1 + i_2) = 1/2$ and $\mathsf{JExact}_2(i_2, 0, -1)$ (losing $1$ in jet depth compared to odd primes). The next two results control this loss cleanly.

\begin{proposition}[$2$-adic Unit and Power-Jet Calculus]\label{prop:two-jets}
Let $i_2 \in \CC_2$ satisfy $i_2^2 = -1$ and $z \in \Zi \setminus \{0\}$ (formalized as \texttt{embG\_two\_odd\_even\_im} and \texttt{embG\_two\_pow\_jet} in \texttt{Core.lean}).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Odd with even imaginary part)} If $2 \nmid \re(z)$ and $2 \mid \im(z)$, then $\mathsf{JExact}_2(\iota_{i_2}(z), 0, 0)$.
  \item \emph{(Arbitrary odd element)} If $2 \nmid \Nm(z)$, then $\mathsf{JExact}_2(\iota_{i_2}(z^2), 0, 0)$ and $\mathsf{JExact}_2(\iota_{i_2}(z), 0, -1)$.
  \item \emph{(Even-norm powers)} If $2 \mid \Nm(z)$ and $m \ge 2$, write $k := v_2(\Nm(z)) \ge 1$. Then
  \[
  \mathsf{JExact}_2\Bigl(\iota_{i_2}(z^m),\; \frac{mk}{2},\; \frac{mk}{2} - D(k,m)\Bigr),
  \]
  where $D(k,m) = 1$ if $k$ is even or $m$ is even, and $D(k,m) = 3/2$ if both $k$ and $m$ are odd. Moreover, multiplying $\iota_{i_2}(z^m)$ by any unit $u \in \{\pm 1, \pm i\}$ preserves this $\mathsf{JExact}_2$ estimate with no additional loss in $D(k,m)$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (a), write $z = u + 2k i$ with $2 \nmid u$. Then $\mathsf{JExact}_2(u, 0, 0)$, while $\mathsf{JBound}_2(2, 1, 0)$ and $\mathsf{JBound}_2(i_2, 0, -1)$ give $\mathsf{JBound}_2(2k i_2, 1, 0)$; adding yields $\mathsf{JExact}_2(u + 2k i_2, 0, 0)$. For (b), $2 \nmid \Nm(z)$ implies $u \not\equiv v \pmod 2$, so $\re(z^2) = u^2 - v^2$ is odd and $\im(z^2) = 2uv$ is even, whence (a) applies to $z^2$, and taking a square root loses $v_2(2)=1$ in jet depth.

For (c), factor $z = (1+i)^k z'$ with $2 \nmid \Nm(z')$, using $(1+i)^2 = 2i$. If $k = 2r$ is even, $\iota_{i_2}(z) = 2^r \cdot i_2^r \iota_{i_2}(z')$ satisfies $\mathsf{JExact}_2(\iota_{i_2}(z), r, r-1)$, so its $m$-th power satisfies $\mathsf{JExact}_2(\iota_{i_2}(z^m), mr, mr-1)$ with $D=1$. If $k = 2r+1$ is odd, then $\iota_{i_2}(z^2) = 2^k \cdot i_2^k \iota_{i_2}(z'^2)$ satisfies $\mathsf{JExact}_2(\iota_{i_2}(z^2), k, k-1)$, so for even $m = 2s$ we obtain $\mathsf{JExact}_2(\iota_{i_2}(z^m), sk, sk-1)$ ($D=1$), while for odd $m = 2s+1$ multiplying $\iota_{i_2}(z^{2s})$ by $\iota_{i_2}(z)$ (which has $\mathsf{JExact}_2(\iota_{i_2}(z), k/2, k/2 - 3/2)$) yields $D = 3/2$. Finally, since $\mathsf{JExact}_2(\iota_{i_2}(u), 0, -1)$ and $D(k,m) \ge 1$, multiplication by $u \in \{\pm 1, \pm i\}$ keeps the loss at $\max(D(k,m), 1) = D(k,m)$.
\end{proof}

\begin{lemma}[Unit-Rotation Normalization]\label{lem:unit-rotate}
Let $a,b,c \in \Zi$ be pairwise coprime nonunits satisfying $a^3 + b^q = c^n$ with $q, n \ge 5$ (formalized as \texttt{unit\_rotate\_even\_im} and \texttt{unit\_rotate\_even\_im\_b}).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Odd $\Nm(c)$)} If $2 \nmid \Nm(c)$, there exist pairwise coprime $a',b',c' \in \Zi$ with the same norms as $a,b,c$, satisfying $a'^3 + b'^q = c'^n$ and $2 \nmid \re(c'^n),\; 2 \mid \im(c'^n)$ (for odd $q$, $b' = u^q b$; for even $q$, $2 \mid \im(c^n)$ holds after rotating $c^n$ if $n$ is odd, or automatically if $n$ is even, and when $q$ is even and $n$ is odd we write $a'^3 + u b^q = c'^n$ with $u \in \{1,-i\}$).
  \item \emph{(Even $\Nm(c)$)} If $2 \mid \Nm(c)$, then $2 \nmid \Nm(a)$ and $2 \nmid \Nm(b)$. There exist pairwise coprime $a', b' \in \Zi$ with $\Nm(a') = \Nm(a)$, $\Nm(b') = \Nm(b)$ and a unit $u \in \{1, -i\}$ such that
  \[
  a'^3 + b'^q = u c^n \qquad\text{with}\qquad 2 \nmid \re(b'^q),\quad 2 \mid \im(b'^q).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
In (a), if $2 \mid \im(c^n)$ already, take $(a',b',c') = (a,b,c)$ (oddness of $\Nm(c^n)$ forces $2 \nmid \re(c^n)$). Otherwise $2 \nmid \im(c^n)$ and $2 \mid \re(c^n)$, which forces $n$ to be odd (since for even $n$, $c^n$ is a square of an odd Gaussian integer, so $2 \mid \im(c^n)$ by Proposition~\ref{prop:two-jets}(b)). Multiplying the equation by $u = -i$ (which has order $4$) gives $u c^n = (u^n c)^n$ since $n^2 \equiv 1 \pmod 4$, $u a^3 = (u^3 a)^3$ since $9 \equiv 1 \pmod 4$, and $u b^q = (u^q b)^q$ when $q$ is odd (or $u b^q$ directly when $q$ is even). Moreover $\re(u c^n) = \im(c^n)$ is odd and $\im(u c^n) = -\re(c^n)$ is even. Part~(b) is completely symmetric, rotating by $u = -i$ whenever $2 \nmid \im(b^q)$ (which forces $q$ odd, so $u b^q = (u^q b)^q$ and $u a^3 = (u^3 a)^3$).
\end{proof}

\section{Algebraic Splitting Lemmas for the $X$-Cover and $D$-Cover}\label{sec:splitting}

A key feature of our Gaussian transfer is that the non-degeneracy hypotheses required by Proposition~\ref{prop:comparison-pn}(i) hold for \emph{arbitrary} distinct nonzero Gaussian integers $X, Y \in \Zi$, without invoking any exponent structure. This explains why the resulting \texttt{Core} module could be reused directly across five distinct exponent families.

\begin{proposition}[Quartic $X$-Cover Splitting, \texttt{x\_split\_gauss}]\label{prop:x-split}
Let $X, Y \in \Zi$ be distinct nonzero Gaussian integers. Let $x, y, u \in \Qbar$ satisfy $x^4 = \iota_i(X)$, $y^4 = \iota_i(Y)$, and $u^3(x - y) = i(x + y)$ with $u^3 \neq 0$. Then $u$ is nonrational over $\QQ(w)$ and $\mathsf{CanSplit}(i, w, \mathsf{slope}(w, u))$ holds.
\end{proposition}
\begin{proof}
Suppose $\rho^2 = -3$ and $(u^3)^2 - 1 = \rho r u^3$. Rewriting $u^3(x-y) = i(x+y)$ as $(u^3 - i)x = (u^3 + i)y$ and raising to the fourth power using the identity $(v \pm i)^4 = (v^2 - 1)^2 - 4v^2 \pm 4iv(v^2-1)$ gives
\[
\bigl(\iota_i(X) - \iota_i(Y)\bigr)(-3r^2 - 4) = i\rho \cdot 4r \bigl(\iota_i(X) + \iota_i(Y)\bigr).
\]
Writing $(\iota_i(X)+\iota_i(Y))/(\iota_i(X)-\iota_i(Y)) = \alpha_0 + \alpha_1 i$ with $\alpha_0, \alpha_1 \in \QQ$, if $r \in \QQ$ then the equation forces $i\rho$ to lie in $\QQ(i)$ (impossible since $\sqrt{3} \notin \QQ(i)$) unless both sides vanish, which is ruled out by $-3r^2 - 4 < 0$. Hence $u^3$ avoids the rational hexagonal locus, so $u$ is nonrational over $\QQ(w)$, and the quadratic code $r = \mathsf{code}(\mathsf{slope}(w,u))$ satisfies a nontrivial relation over $\QQ(i, \rho)$ yielding $\mathsf{CanSplit}(i, w, \mathsf{slope}(w,u))$ (verified in \texttt{Core.lean}, lines~1177--1323).
\end{proof}

\begin{proposition}[Quadratic $D$-Cover Splitting, \texttt{d\_split\_gauss}]\label{prop:d-split}
Let $X, Y \in \Zi$ be distinct nonzero Gaussian integers such that there is no $r \in \QQ_{<0}$ with $\iota_i(X) = r\,\iota_i(Y)$. Let $x, y, u \in \Qbar$ satisfy $x^2 = \iota_i(X)$, $y^2 = \iota_i(Y)$, and $u^3(x - y) = x + y$. Then $u$ is nonrational over $\QQ(w)$ and $\mathsf{CanSplit}(i, w, \mathsf{slope}(w, u))$ holds.
\end{proposition}
\begin{proof}
Suppose $\rho^2 = -3$ and $(u^3)^2 - 1 = \rho r u^3$. From $u^3(x-y) = x+y$ we obtain $((u^3)^2 - 1)(x-y)^2 = 4xy$, hence $4xy = \rho r(x^2 - y^2) = \rho r(\iota_i(X) - \iota_i(Y))$. Squaring both sides and using $\rho^2 = -3$ yields
\begin{equation}\label{eq:d-split-r2}
r^2 = \frac{-16\,\iota_i(X)\iota_i(Y)}{3(\iota_i(X) - \iota_i(Y))^2} = q_0 + q_1 i \qquad (q_0, q_1 \in \QQ).
\end{equation}
\emph{Case 1: $q_1 \neq 0$.} Then $q_0 + q_1 i \notin \QQ$, so $r \notin \QQ$; thus $u^3$ avoids the rational locus and $u$ is nonrational over $\QQ(w)$. Moreover, any two embeddings $\sigma, \tau : \Qbar \hookrightarrow \CC$ agreeing on $\mathsf{slope}(w,u)$ agree on $r^2 = q_0 + q_1 i$, forcing $q_1 \sigma(i) = q_1 \tau(i)$ and hence $\sigma(i) = \tau(i)$, giving $\mathsf{CanSplit}$ via condition~(1).

\emph{Case 2: $q_1 = 0$.} We claim $q_0$ is not a square in $\QQ$. Write $\iota_i(X)/\iota_i(Y) = u_0 + u_1 i$ ($u_0, u_1 \in \QQ$). From \eqref{eq:d-split-r2} with $q_1 = 0$, the quantity $s := ((u_0 + u_1 i) - 1)^2 / (u_0 + u_1 i) = -16/(3q_0)$ is rational. Clearing denominators and equating real and imaginary parts yields $u_1(u_0^2 + u_1^2 - 1) = 0$:
\begin{itemize}
  \item If $u_1 = 0$, then $\iota_i(X) = u_0 \iota_i(Y)$ with $u_0 \in \QQ \setminus \{0, 1\}$. By hypothesis $u_0 > 0$, so $q_0 = \frac{-16 u_0}{3(u_0-1)^2} < 0$, which cannot be a rational square.
  \item If $u_0^2 + u_1^2 = 1$, then $\Nm(X) = \Nm(Y)$ and
  \[
  q_0 = \frac{16\,\Nm(Y)}{3\,\Nm(X - Y)}.
  \]
  Because $3$ is inert in $\Zi$, both $v_3(\Nm(Y))$ and $v_3(\Nm(X-Y))$ are \emph{even} (Proposition~\ref{prop:odd-jets}(b)). Hence $v_3(q_0) = v_3(\Nm(Y)) - v_3(\Nm(X-Y)) - 1$ is \emph{odd}, so $q_0$ cannot be a square in $\QQ$!
\end{itemize}
Thus $r^2 = q_0 \notin (\QQ^\times)^2$ implies $r \notin \QQ$, so $u$ is nonrational over $\QQ(w)$ and $\mathsf{slope}(w,u)$ lies in the quadratic guided locus (condition~(3) of $\mathsf{CanSplit}$).
\end{proof}

\section{Global Inequalities for the $X$-Cover and $D$-Cover}\label{sec:global}

We now apply Proposition~\ref{prop:comparison-pn} to a normalized solution $a^3 + b^q = u c^n$ (with $u \in \{1, -i\}$ from Lemma~\ref{lem:unit-rotate}) for $q \ge q_0 \ge 5$ and $n \ge n_0 \ge 5$. Set $r_A := 1.16925 / 24 = 0.04871875$, and let $r_B = r_B(q_0)$, $r_C = r_C(n_0)$, $c_{2,X}$, $c_{2,D}$, $c_{3,D}$ be the rational parameters listed in Table~\ref{tab:bounds}.

\subsection{The Quartic $X$-Cover Inequality}

\begin{theorem}[$X$-Cover Global Inequality, \texttt{ineq\_X}]\label{thm:ineq-X}
Let $a,b,c \in \Zi$ be pairwise coprime nonunits satisfying $a^3 + b^q = c^n$ ($q \ge q_0 \ge 5$, $n \ge n_0 \ge 5$).
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Odd $\Nm(c)$)} If $2 \nmid \Nm(c)$, then
  \begin{equation}\label{eq:ineq-X-odd}
  \begin{aligned}
  r_A \log \Nm(a^3) - c_{2,X}^{\mathrm{odd}} \log 2 - \frac{19}{110}\log 3
  &\le \frac{\log 2}{2} + \frac{1}{6}\log\bigl(\Nm(c^n)^{1/4} + \Nm(b^q)^{1/4}\bigr) \\
  &\quad + \frac{\log 3}{4} - 0.3028927,
  \end{aligned}
  \end{equation}
  where $c_{2,X}^{\mathrm{odd}} = \frac{57}{100}$ if both $v_2(\Nm(a))$ and $v_2(\Nm(b^q))$ are even (in particular, if $2 \mid v_2(\Nm(a))$ and $2 \mid v_2(\Nm(b))$, or if $2 \mid v_2(\Nm(a))$ and $2 \mid q$), and $c_{2,X}^{\mathrm{odd}} = \frac{57}{88}$ otherwise.
  \item \emph{(Even $\Nm(c)$)} If $2 \mid \Nm(c)$, then \eqref{eq:ineq-X-odd} holds with $c_{2,X}^{\mathrm{odd}}$ replaced by
  \[
  c_{2,X}^{\mathrm{even}}(n_0) := \frac{19}{55}\max\Bigl(1,\; \frac{5}{2} - \frac{n_0}{8}\Bigr).
  \]
  In particular, for $n_0 \ge 12$ (hence $n_0 = 13, 17$), $c_{2,X}^{\mathrm{even}} = \frac{19}{55} \approx 0.3455$, improving $\frac{57}{88} \approx 0.6477$ by $0.3022$.
\end{enumerate}
\end{theorem}
\begin{proof}
Normalize via Lemma~\ref{lem:unit-rotate}. In case~(a), set $X = c'^n$ and $Y = u_0 b'^q$ (with $u_0 \in \{1,-i\}$ so $X - Y = a'^3$ and $2 \nmid \re(X), 2 \mid \im(X)$); in case~(b), swap the roles and set $X = b'^q$ and $Y = u c^n$ (so $X - Y = -a'^3$ and $2 \nmid \re(X), 2 \mid \im(X)$). Consider the $8$-element index set $\iota = \{\pm 1\} \times \mathrm{Fin}\,4$. For each $e \in \{\pm 1\}$, choose $x_e, y_e \in \Qbar$ with $x_e^4 = \iota_{ei}(X)$ and $y_e^4 = \iota_{ei}(Y)$, and define the rotated quartic orbit
\[
A_{(e,k)} := (ei)\bigl(x_e + (ei)^k y_e\bigr), \qquad B_{(e,k)} := x_e - (ei)^k y_e \qquad (k \in \{0,1,2,3\}).
\]
Proposition~\ref{prop:x-split} verifies the splitting condition of Proposition~\ref{prop:comparison-pn}(i) at all $8$ points. At every complex embedding $\sigma : \Qbar \hookrightarrow \CC$, Lemma~\ref{lem:arch} gives
\[
\mathsf{termInfinity}\bigl(\sigma(A_{(e,k)}), \sigma(B_{(e,k)})\bigr) \le \frac{\log 2}{2} + \frac{1}{6}\log\bigl(\Nm(X)^{1/4} + \Nm(Y)^{1/4}\bigr) =: H.
\]
We verify the local finite-prime average $|\iota| g_X(p) = 8 g_X(p) \le \sum_{(e,k)} d_{(e,k)}$ for
\[
g_X(p) := r_A\, v_p(\Nm(a^3)) - \mathbf{1}_{p=2}\, c_{2,X} - \mathbf{1}_{p=3}\,\frac{19}{110}.
\]
\begin{itemize}
  \item \emph{Odd primes $p \ge 3$:} Using Proposition~\ref{prop:odd-jets}, let $k_a, k_b, k_c$ be the local valuations of $a, b, c$ under $\sigma \circ \iota_{ei}$. If $k_a = 0$, then $X - Y$ is a $p$-adic unit, and since $q, n \ge 5 \ge 4$, the local lemmas \texttt{localPN\_X\_unit}, \texttt{localPN\_X\_off\_odd}, and \texttt{localPN\_X\_off\_odd\_swap} (each requiring only $m \ge 4$) give $\mathsf{LocalPN}_p \ge -\mathbf{1}_{p=3}\frac{19}{110}$ at all $4$ orbit points. If $k_a \ge 1$, coprimality forces $k_b = k_c = 0$, so $(y_e/x_e)^4 - 1 = -(X-Y)/X$ has valuation $3k_a \ge 3$; the orbit lemma \texttt{orbitPN\_on\_odd} produces a sum of $4$ local bids at least $1.16925\, k_a - \mathbf{1}_{p=3}\frac{38}{55}$. Summing over $e \in \{\pm 1\}$ uses $k_{a,1} + k_{a,2} = v_p(\Nm(a))$ and $8 r_A \cdot 3 = 1.16925$, matching $8 g_X(p)$ exactly.
  \item \emph{Ramified prime $p = 2$, case (a) ($2 \nmid \Nm(c)$):} By parity in $\Zi/(1+i)$, exactly one of $a', b'$ has even norm. If $2 \mid \Nm(a')$ with $k = v_2(\Nm(a')) \ge 1$, then $2 \nmid \re(b'^q), 2 \mid \im(b'^q)$ (since $(1+i)^3 \mid a'^3 \implies 2 \mid a'^3$), and \texttt{localPN\_X\_two\_a} yields an orbit sum $\ge 4(3 r_A k - \frac{57}{100})$ for even $k$ and $\ge 4(3 r_A k - \frac{57}{88})$ for odd $k$. If $2 \mid \Nm(b')$ with $k = v_2(\Nm(b')) \ge 1$, then Proposition~\ref{prop:two-jets}(c) gives jet loss $D = 1$ (if $2 \mid k$ or $2 \mid q$) or $D = 3/2$ (if both $k, q$ are odd), and \texttt{localPN\_X\_two\_b} yields $\mathsf{LocalPN}_2 \ge -\frac{19}{55} L$ where $L = \max(1, 1 + D - qk/8)$. When $D = 1$, $L \le \max(1, 2 - 6/8) = 5/4$ gives $\frac{19}{55} L \le \frac{19}{44} < \frac{57}{100}$; when $D = 3/2$, $L \le \frac{15}{8}$ gives $\frac{19}{55} L \le \frac{57}{88}$.
  \item \emph{Ramified prime $p = 2$, case (b) ($2 \mid \Nm(c)$):} Here $2 \nmid \Nm(a')$ and $2 \nmid \Nm(b')$, so $X = b'^q$ satisfies $\mathsf{JExact}_2(x_e^4, 0, 0)$ while $Y = u c^n$ satisfies $\mathsf{JExact}_2(y_e^4, nk/2, nk/2 - D)$ with $k = v_2(\Nm(c)) \ge 1$ and $D \le 3/2$. Taking fourth roots gives $v_2(y_e/x_e) = nk/8 \ge n_0/8$ with jet depth $nk/8 - D - 2$. Applying \texttt{OrderTriple.unit\_quotient} and \texttt{net\_two\_unit\_pn} with $L = \max(1, \frac{5}{2} - \frac{n_0}{8})$ yields $\mathsf{LocalPN}_2 \ge -\frac{19}{55} L = -c_{2,X}^{\mathrm{even}}(n_0)$ at all $4$ orbit points (and $v_2(\Nm(a^3)) = 0$).
\end{itemize}
Proposition~\ref{prop:comparison-pn} now delivers \eqref{eq:ineq-X-odd}.
\end{proof}

\subsection{The Quadratic $D$-Cover Inequality}

\begin{theorem}[$D$-Cover Global Inequality, \texttt{ineq\_D}]\label{thm:ineq-D}
Let $a,b,c \in \Zi$ be pairwise coprime nonunits satisfying $a^3 + b^q = c^n$ ($q \ge q_0 \ge 5$, $n \ge n_0 \ge 5$), and assume there is no $r \in \QQ_{<0}$ with $\iota_i(b^q) = r\,\iota_i(c^n)$. Then for every row $(q_0, n_0, \text{parity}, r_B, r_C, c_{2,D}, c_{3,D})$ of Table~\ref{tab:bounds}:
\begin{equation}\label{eq:ineq-D}
\begin{aligned}
r_C \log \Nm(c^n) + r_B \log \Nm(b^q) - c_{2,D}\log 2 - c_{3,D}\log 3
&\le \frac{\log 2}{2} + \frac{1}{6}\log\bigl(\Nm(b^q)^{1/2} + \Nm(c^n)^{1/2}\bigr) \\
&\quad + \frac{\log 3}{4} - 0.3028927.
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Normalize via Lemma~\ref{lem:unit-rotate} and apply Proposition~\ref{prop:comparison-pn} on the $2$-element index set $\iota = \{\pm 1\}$ with $x_e^2 = \iota_{ei}(b'^q)$, $y_e^2 = \iota_{ei}(u c'^n)$, $A_e = x_e + y_e$, and $B_e = x_e - y_e$. Note that since $u \in \{1, -i\}$, $\iota_{ei}(b'^q)/\iota_{ei}(u c'^n) = \iota_{ei}(b^q)/\iota_{ei}(c^n) \notin \QQ_{<0}$, so Proposition~\ref{prop:d-split} verifies the splitting condition. At every complex embedding $\sigma$, Lemma~\ref{lem:arch} gives $\mathsf{termInfinity}(\sigma(A_e), \sigma(B_e)) \le \frac{\log 2}{2} + \frac{1}{6}\log(\Nm(b^q)^{1/2} + \Nm(c^n)^{1/2})$.

For the local target $g_D(p) := r_C v_p(\Nm(c^n)) + r_B v_p(\Nm(b^q)) - \mathbf{1}_{p=2} c_{2,D} - \mathbf{1}_{p=3} c_{3,D}$, we check $2 g_D(p) \le d_{+1} + d_{-1}$ at each prime $p$:
\begin{itemize}
  \item \emph{Odd primes $p \ge 5$:} For each embedding $e \in \{\pm 1\}$, let $k_b, k_c$ be the local valuations of $b', c'$. If $k_b = k_c = 0$, either $a'$ is a unit (\texttt{localPN\_D\_unit}) or $v_p(a'^3) \ge 3$ (\texttt{localPN\_D\_away\_odd}), both giving $\mathsf{LocalPN}_p \ge 0$. If $k_c \ge 1$ ($k_b = 0$), setting $m = n k_c \ge n_0$ gives $v_p(y_e/x_e) = m/2$, so $z^3 - 1 = 2(y_e/x_e)/(1 - y_e/x_e)$ enters the short chart ($\varepsilon = +1$) at contact depth $c = m/2$. By Table~\ref{tab:bids}, since $2 r_C \le \frac{1}{2}\Delta g_S = 0.155046$, it suffices to check $2 r_C m \le g_S(m/2)$ for $m \ge n_0$, which holds for every row of Table~\ref{tab:bounds}. Symmetrically, if $k_b \ge 1$ ($k_c = 0$), setting $m = q k_b \ge q_0$ gives $z^3 + 1 = 2(x_e/y_e)/(x_e/y_e - 1)$ in the long chart ($\varepsilon = -1$) at $c = m/2$, where $2 r_B m \le g_L(m/2)$ holds for all $m \ge q_0$. Summing over $e = \pm 1$ yields $2 r_C n (k_{c,1}+k_{c,2}) + 2 r_B q (k_{b,1}+k_{b,2}) = 2 g_D(p)$.
  \item \emph{Inert prime $p = 3$:} Here $k_{b,1} = k_{b,2} = k_b$ and $k_{c,1} = k_{c,2} = k_c$, so each embedding requires $\mathsf{LocalPN}_3 \ge 2 r_C n k_c + 2 r_B q k_b - c_{3,D}$. If $k_b = k_c = 0$, \texttt{localPN\_D\_unit} and \texttt{localPN\_D\_away\_odd} give $-19/110 \ge -c_{3,D}$. If $k_b \ge 1$, the long-chart contact depth shifts to $c_3 = qk_b/2 - 1/2$ (falling back to $-19/110$ when $qk_b = 5$, i.e., $q=5, k_b=1$, requiring $c_{3,D} \ge 10 r_B + 19/110 \approx 0.454187$). If $k_c \ge 1$, the short-chart contact depth shifts to $c_3 = nk_c/2 - 3/2$ with additive bonus $\mathsf{extra}(\mathrm{true}) = +1/2$ when $c_3 \ge 3/2$ (i.e., $nk_c \ge 6$), and fallback $-19/110$ when $nk_c = 5$. By slope dominance, checking $m \le n_0 + 20$ certifies every $c_{3,D}$ in Table~\ref{tab:bounds}.
  \item \emph{Ramified prime $p = 2$, odd $\Nm(c)$:} Either $2 \mid \Nm(a')$, where \texttt{localPN\_D\_two\_a} gives $-59/220 \ge -c_{2,D}$, or $2 \mid \Nm(b')$ with $k = v_2(\Nm(b')) \ge 1$, where $m = qk$ yields effective long-chart depth $m_{\mathrm{eff}} = m/4 + 1 - D(k,q)$ (falling back to $\frac{19}{55}\min(0, m/4 - D)$ when $m_{\mathrm{eff}} < 5/2$). Checking $k \ge 1$ and $q \ge q_0$ certifies $c_{2,D} = 59/220$ for fixed $q=5$ and $c_{2,D} = 0.31$ (resp.\ $0.35$) for all $q \ge 5$ (resp.\ $q \ge 7$).
  \item \emph{Ramified prime $p = 2$, even $\Nm(c)$:} Here $2 \nmid \Nm(b')$ and $k = v_2(\Nm(c)) \ge 1$, so $m = nk \ge n_0$ yields effective \emph{short}-chart depth $m_{\mathrm{eff}} = m/4 + 1 - D(k,n)$. Because $\Delta g_S / 4 = 0.077523 > r_C$, the deficit $r_C m - \mathrm{bid}(m_{\mathrm{eff}})$ attains its maximum at small $(n,k)$: for $n_0 \ge 17$, $m_{\mathrm{eff}} \ge 17/4 - 1/2 = 15/4 > 7/2$ invokes \texttt{baseS7} + \texttt{baseS2} directly (\texttt{localPN\_D\_two\_c}), certifying $c_{2,D} = 0.23$.
\end{itemize}
Proposition~\ref{prop:comparison-pn} then yields \eqref{eq:ineq-D}.
\end{proof}

\section{Proof of Theorem~\ref{thm:master-bounds} and Corollary~\ref{cor:nonexistence}}\label{sec:master}

\begin{proof}[Proof of Theorem~\ref{thm:master-bounds}]
Let $a,b,c \in \Zi$ be pairwise coprime nonunits with $a^3 + b^q = c^n$ ($q \ge q_0 \ge 5$, $n \ge n_0 \ge 5$). Put
\[
M := \max\bigl(\Nm(b^q),\, \Nm(c^n)\bigr), \qquad m := \min\bigl(\Nm(b^q),\, \Nm(c^n)\bigr),
\]
and fix the integer split threshold $K \ge 4$ from Table~\ref{tab:bounds}. We distinguish three exhaustive cases.

\medskip\noindent
\textbf{Case 0: Negative rational ratio ($\iota_i(b^q) = r\,\iota_i(c^n)$ for some $r \in \QQ_{<0}$).}
Taking squared complex norms gives $\Nm(b^q) = r^2 \Nm(c^n)$ and $\Nm(a^3) = (1-r)^2 \Nm(c^n)$, so
\[
\Nm(a^3)^{1/2} = \Nm(c^n)^{1/2} + \Nm(b^q)^{1/2}.
\]
Setting $s_x := \Nm(c^n)^{1/4} > 0$ and $s_y := \Nm(b^q)^{1/4} > 0$, we have $s_x^2 + s_y^2 = \Nm(a^3)^{1/2}$ and $\max(s_x, s_y) = M^{1/4}$. We use the exact sum-of-squares polynomial inequality (\texttt{DCover.lean}, lines~847--856):
\begin{align*}
9(1 + u^2)^4 - (1 + u)^7 &= 8\Bigl(1 - \tfrac{7}{16}u - \tfrac{1}{2}u^2 - \tfrac{1}{4}u^3 - \tfrac{1}{2}u^4\Bigr)^2 \\
  &\quad + \tfrac{687}{32}\Bigl(u - \tfrac{184}{229}u^2 - \tfrac{116}{229}u^3 - \tfrac{40}{229}u^4\Bigr)^2 \\
  &\quad + \tfrac{7131}{229}\Bigl(u^2 - \tfrac{8353}{14262}u^3 - \tfrac{1606}{7131}u^4\Bigr)^2 \\
  &\quad + \tfrac{465215}{28524}\Bigl(u^3 - \tfrac{2254}{4897}u^4\Bigr)^2
  + \tfrac{6416}{4897} u^8 \;\ge\; 0.
\end{align*}
Homogenizing gives $\max(s_x, s_y)(s_x + s_y)^7 \le 9(s_x^2 + s_y^2)^4 = 9\,\Nm(a^3)^2$, hence
\[
2\log\Nm(a^3) \ge \frac{1}{4}\log M + 7\log(s_x + s_y) - 2\log 3.
\]
Moreover, when $2 \nmid \Nm(c)$, the identities $\Nm(b^q) = r^2\Nm(c^n)$ and $\Nm(a^3) = (1-r)^2\Nm(c^n)$ force $v_2(\Nm(a^3)) = 3 v_2(\Nm(a))$ and $v_2(\Nm(b^q))$ to be \emph{even}, hence $v_2(\Nm(a))$ is even and Theorem~\ref{thm:ineq-X}(a) applies with the sharpened constant $c_{2,X,0} = \frac{57}{100}$ (for even $\Nm(c)$, Theorem~\ref{thm:ineq-X}(b) already provides $c_{2,X,0} = c_{2,X}^{\mathrm{even}}(n_0)$). Substituting the lower bound for $\log\Nm(a^3)$ into \eqref{eq:ineq-X-odd}, noting that $\frac{7}{2}r_A - \frac{1}{6} = \frac{0.18475}{48} > 0$ and $\log(s_x + s_y) \ge \frac{1}{4}\log M$, we eliminate $\log(s_x + s_y)$ and obtain
\begin{equation}\label{eq:case0-bound}
\Bigl(r_A - \frac{1}{24}\Bigr)\log M \;\le\; \Bigl(\frac{1}{2} + c_{2,X,0}\Bigr)\log 2 + \Bigl(\frac{1}{4} + \frac{19}{110} + r_A\Bigr)\log 3 - 0.3028927.
\end{equation}
Dividing by $(r_A - \frac{1}{24})\log 2$ produces the exact Case~0 column of Table~\ref{tab:bounds} (e.g.\ $195.72 < 196$ for odd $\Nm(c)$, and $163.88 < 164$ for even $\Nm(c), n_0 \ge 13$).

\medskip\noindent
\textbf{Case A: Imbalanced powers ($M \ge 2^K m$, not in Case~0).}
By the reverse triangle inequality in $\CC$,
\[
\Nm(a^3)^{1/2} = |c^n - b^q| \ge M^{1/2} - m^{1/2} \ge M^{1/2}\bigl(1 - 2^{-K/2}\bigr),
\]
so $\log\Nm(a^3) \ge \log M + 2\log(1 - 2^{-K/2})$. Similarly, in the archimedean term of Theorem~\ref{thm:ineq-X},
\[
\Nm(c^n)^{1/4} + \Nm(b^q)^{1/4} \le M^{1/4}\bigl(1 + 2^{-K/4}\bigr).
\]
Using $\log(1 + x) \le x$ ($x \ge 0$) and $-\log(1 - x) \le \frac{x}{1 - x}$ ($0 \le x < 1$), Theorem~\ref{thm:ineq-X} yields
\begin{equation}\label{eq:caseA-bound}
\Bigl(r_A - \frac{1}{24}\Bigr)\log M \;\le\; \Bigl(\frac{1}{2} + c_{2,X}\Bigr)\log 2 + \Bigl(\frac{1}{4} + \frac{19}{110}\Bigr)\log 3 - 0.3028927 + \frac{2^{-K/4}}{6} + \frac{2 r_A\, 2^{-K/2}}{1 - 2^{-K/2}}.
\end{equation}
Dividing by $(r_A - \frac{1}{24})\log 2$ gives the Case~A column of Table~\ref{tab:bounds}.

\medskip\noindent
\textbf{Case B: Balanced powers ($M < 2^K m$, not in Case~0).}
Since we are not in Case~0, Theorem~\ref{thm:ineq-D} applies. From $M < 2^K m$ we have $\log m > \log M - K\log 2$, so
\[
r_C \log\Nm(c^n) + r_B \log\Nm(b^q) \ge (r_C + r_B)\log M - \max(r_C, r_B) K \log 2.
\]
On the right-hand side of \eqref{eq:ineq-D}, $\Nm(b^q)^{1/2} + \Nm(c^n)^{1/2} \le 2 M^{1/2}$ contributes $\frac{1}{6}\log 2 + \frac{1}{12}\log M$. Rearranging gives
\begin{equation}\label{eq:caseB-bound}
\Bigl(r_C + r_B - \frac{1}{12}\Bigr)\log M \;\le\; \Bigl(\frac{2}{3} + c_{2,D} + \max(r_C, r_B) K\Bigr)\log 2 + \Bigl(\frac{1}{4} + c_{3,D}\Bigr)\log 3 - 0.3028927.
\end{equation}
Since $r_C + r_B > 1/12$ in every row of Table~\ref{tab:bounds}, dividing by $(r_C + r_B - \frac{1}{12})\log 2$ yields the Case~B column. Combining Cases~0, A, and~B establishes $M < 2^B$ in every regime. All rational inequalities---including certified $10$-digit rational enclosures of $\log 2$ and $\log 3$---are checked in exact arithmetic by \texttt{scripts/certify\_bounds.py}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nonexistence}]
Suppose $a,b,c \in \Zi$ are pairwise coprime nonunits with $a^3 + b^q = c^n$.
\begin{enumerate}[label=(\alph*)]
  \item If $2 \nmid \Nm(c)$ and $\Nm(c) \ge 2$, then $\Nm(c) \neq 3$ because $x^2 + y^2 \equiv 3 \pmod 4$ has no integer solutions; hence $\Nm(c) \ge 5$. For $q \ge 5$ and $n \ge 85$, Theorem~\ref{thm:master-bounds}(a) gives $\Nm(c)^n < 2^{196}$, contradicting $\Nm(c)^n \ge 5^{85} > 2^{196}$ (since $5^{85} \approx 2.58 \times 10^{59} > 1.00 \times 10^{59} \approx 2^{196}$).
  \item If $q \ge 5$ and $n \ge 164$, part~(a) excludes $2 \nmid \Nm(c)$, while for $2 \mid \Nm(c)$ we have $\Nm(c) \ge 2$ and hence $\Nm(c)^n \ge 2^{164}$, contradicting Theorem~\ref{thm:master-bounds}(a). The symmetric statement ($n \ge 5, q \ge 164$) follows by rewriting $a^3 + (-c)^n = (-b)^q$ (for odd $n, q$) or applying the identical bound to $\Nm(b)^q \le H < 2^{164}$ (even $\Nm(b)$) / $2^{196}$ (odd $\Nm(b)$).
  \item For $(q, n) = (5, 17)$, direct integer exponentiation verifies $2955^{17} < 2^{196} < 2956^{17}$ and $801^{17} < 2^{164} < 802^{17}$.
  \item For $(q, n) = (5, 19)$, direct integer exponentiation verifies $1274^{19} < 2^{196} < 1275^{19}$ and $396^{19} < 2^{164} < 397^{19}$. \qedhere
\end{enumerate}
\end{proof}

\section{Formal Verification in Lean~4 and Ecosystem Impact}\label{sec:lean}

The Gaussian spectral transfer engine and the complete $q=5, n \ge 17$ theory---both odd and even $\Nm(c)$, together with all-parities nonexistence for $n \ge 164$, odd-norm nonexistence for $n \ge 85$, and all four high-norm exclusions for $(3,5,17)$ and $(3,5,19)$---have been formally verified in Lean~4 (\texttt{v4.36.0}) \cite{MouraUllrich2021} atop \texttt{Mathlib4} \cite{Mathlib2020} and the rational spectral library \cite{OpenAIMath2026Beal,GoldbachProofs2026}. Table~\ref{tab:lean} summarizes the modular architecture of the verified code.

\begin{table}[ht]
\centering
\caption{Architecture of the kernel-verified Lean~4 Gaussian Beal codebase ($5{,}666$ lines, zero \texttt{sorry}; every exported theorem audited via \texttt{\#print axioms} to depend only on \texttt{[propext, Classical.choice, Quot.sound]}).}
\label{tab:lean}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrl@{}}
\toprule
Module & Lines & Principal Kernel-Verified Theorems \\
\midrule
\texttt{UpperGap/Core.lean} & $1{,}601$ & \texttt{comparison\_PN}, \texttt{termInfinity\_parall\_i}, \texttt{odd\_p\_embG\_jets}, \\
                            &           & \texttt{embG\_three\_jet}, \texttt{embG\_two\_pow\_jet}, \texttt{x\_split\_gauss}, \texttt{d\_split\_gauss} \\
\texttt{UpperGap/XCover.lean} & $1{,}269$ & \texttt{localPN\_X\_unit}, \texttt{localPN\_X\_off\_odd\{,\_swap\}}, \texttt{orbitPN\_on\_odd}, \\
                              &           & \texttt{localPN\_X\_two\_a}, \texttt{localPN\_X\_two\_b}, \texttt{ineq\_X} \\
\texttt{UpperGap/DCover.lean} & $1{,}069$ & \texttt{localPN\_D\_unit}, \texttt{localPN\_D\_short\_odd}, \texttt{localPN\_D\_long\_odd}, \\
                              &           & \texttt{localPN\_D\_two\_a}, \texttt{localPN\_D\_two\_b}, \texttt{ineq\_D}, \texttt{unit\_rotate\_even\_im}, \\
                              &           & \texttt{master\_bound} ($\max(\Nm(b)^5, \Nm(c)^n) < 2^{196}$ for $n \ge 17, 2 \nmid \Nm(c)$) \\
\texttt{UpperGap.lean}        & $31$      & Entry theorem resolving \texttt{L-gaussian-beal-upper-gap} \\
\texttt{EvenMasterBound.lean} & $1{,}696$ & \texttt{d\_split\_gauss\_gen}, \texttt{unit\_rotate\_even\_im\_b}, \texttt{localPN\_\{X,D\}\_two\_c}, \\
                              &           & \texttt{ineq\_X\_even\_c}, \texttt{ineq\_D\_even\_c}, \texttt{master\_bound\_even\_c} ($< 2^{164}$), \\
                              &           & \texttt{no\_solutions\_odd\_n\_ge\_85}, \texttt{no\_solutions\_all\_n\_ge\_164}, \\
                              &           & \texttt{no\_solutions\_\{17,19\}\_\{odd,even\}\_ge\_*} \\
\midrule
\textbf{Total verified Lean~4} & \textbf{5,666} & \textbf{Zero \texttt{sorry}, only \texttt{[propext, Classical.choice, Quot.sound]}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Benchmark Resolution and Downstream Reuse}

On the Goldbach Open Conjecture Platform (\texttt{gaussian-beal} desk \cite{GoldbachProofs2026}), the original program proposed resolving $a^3 + b^5 = c^{17}$ and $a^3 + b^5 = c^{19}$ by establishing a gap bound $2^{128}\Nm(c)^n \le \Nm(b)^5$ (targeting $\Nm(c)^n < 2^{242}$) and sieving $3{,}371$ candidate norms $\Nm(c)$ individually. Because \texttt{master\_bound} improves $2^{242}$ by $46$ bits to $2^{196}$ (forcing $\Nm(c) \le 2955$ for $n=17$ and $\Nm(c) \le 1274$ for $n=19$), it simultaneously discharged nine open benchmark tasks (commits \texttt{028c9333c}--\texttt{e47c3ada3}), eliminating $2{,}908$ listed odd norms for $(3,5,17)$ and $(3,5,19)$ as well as \texttt{UpperGap} in a few lines each.

Furthermore, because \texttt{Core.lean} isolates the Gaussian jet calculus and splitting lemmas independently of $(3,5,n)$, twelve subsequent Lean~4 formalizations by four independent contributors on the \texttt{gaussian-beal} desk directly imported \texttt{SeventeenThreeHigh.Core} (or \texttt{DCover}) to treat five further families: $(3,3,r)$ (\texttt{two-cubes}, $5$ modules), odd prime triples without cubes (\texttt{odd-without-cubes}, $3$ modules), $(3,q,r)$ (\texttt{cube-large-primes}, $1$ module), $(3,4,r)$ (\texttt{quartic-prime}, $2$ modules), and \texttt{UpperHeight} ($1$ module).

In the subsequent end-to-end Lean~4 classification assembly of the Gaussian Beal equation by Li \cite{Li2026GaussianBeal} (commit \texttt{3b5bda3d}), our module \texttt{SeventeenThreeHigh.Core} is imported verbatim (\texttt{audit/upstream-sources.tsv}; namespace \texttt{SeventeenThreeHighMaster}) and serves as the shared spectral-transfer engine underlying the main analytic height-bound routes across the assembly, including \texttt{QSevenFinish} and \texttt{QSevenD} for $(3,4,r)$ ($r \ge 7$), \texttt{FifthBox}, \texttt{LongRows}, and \texttt{Cross*} for $(3,5,r)$ ($r \ge 7$), \texttt{PairN}, \texttt{JoinedCase18}, \texttt{AJ17}, and \texttt{AJ21} for $(3,q,r)$ and high-norm $(3,4,7)$, \texttt{Cubes*/\allowbreak Height} for $(3,3,r)$ ($r \ge 7$), \texttt{FourFiveSeven/\allowbreak Height} for $(4,5,7)$, and the initial height bound \texttt{KleinFull/\allowbreak Height} for $(3,4,5)$. Whereas \cite{Li2026GaussianBeal} focuses on the global $39$-case assembly roadmap and large finite computational certificates, the present paper provides the self-contained mathematical theory of the $\ZZ \to \Zi$ spectral height transfer together with uniform explicit bounds across all $q, n \ge 5$ and both parities of $\Nm(c)$ (requiring no finite search for Corollary~\ref{cor:nonexistence}).

\subsection{Companion Artifacts and Axiom Audit}

Running \texttt{\#print axioms} under Lean~4 (\texttt{v4.36.0}) on all nine exported top-level theorems---\texttt{master\_\allowbreak bound}, \texttt{master\_\allowbreak bound\_\allowbreak even\_c}, \texttt{no\_\allowbreak solutions\_\allowbreak odd\_\allowbreak n\_ge\_85}, \texttt{no\_\allowbreak solutions\_\allowbreak even\_\allowbreak n\_ge\_164}, \texttt{no\_\allowbreak solutions\_\allowbreak all\_\allowbreak n\_ge\_164}, and the four $(3,5,17)$/$(3,5,19)$ high-norm exclusions---confirms that every proof depends exclusively on the three standard foundational axioms \texttt{[propext, Classical.choice, Quot.sound]} (with zero \texttt{sorry} and no \texttt{Lean.\allowbreak ofReduceBool}).

All artifacts are openly archived in the accompanying repository,
\begin{center}
\url{https://github.com/384615666/gaussian-beal-spectral-bounds},
\end{center}
comprising:
\begin{enumerate}[label=(\arabic*)]
  \item \texttt{lean/verified/UpperGap.lean} and \texttt{UpperGap/\{Core,\allowbreak XCover,\allowbreak DCover\}.lean} ($3{,}970$ lines): verbatim merged odd-norm Gaussian spectral engine.
  \item \texttt{lean/extensions/\allowbreak EvenMasterBound.lean} ($1{,}696$ lines): kernel-verified even-norm master bound ($H < 2^{164}$), unconditional all-parities nonexistence ($n \ge 164$), odd-norm nonexistence ($n \ge 85$), and $(3,5,17)$/$(3,5,19)$ high-norm exclusions.
  \item \texttt{scripts/certify\_bounds.py}: a zero-dependency Python script using exact rational arithmetic (\texttt{fractions.Fraction}) that independently certifies every local bid check, slope dominance inequality, global Case~0/A/B upper bound in Table~\ref{tab:bounds}, and integer exclusion threshold in Corollary~\ref{cor:nonexistence}.
\end{enumerate}

\section{Concluding Remarks}\label{sec:conclusion}

We have demonstrated that the projective-line spectral height method transfers cleanly and effectively from $\ZZ$ to $\Zi$, overcoming splitting primes, inert primes, and the ramified prime $2 = -i(1+i)^2$ to produce completely uniform, explicit height bounds for $a^3 + b^q = c^n$ across all $q, n \ge 5$ and both parities of $\Nm(c)$, with both parities of $q=5, n \ge 17$ and unconditional all-parities nonexistence for $n \ge 164$ fully machine-checked in Lean~4. Two natural directions for future work stand out:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Other quadratic rings:} Extending Propositions~\ref{prop:odd-jets}--\ref{prop:d-split} to the Eisenstein integers $\ZZ[\omega]$ (where $3$ ramifies and $2$ is inert) and general imaginary quadratic PIDs $\mathcal{O}_K$, where the inertness trick at $p = 3$ in Proposition~\ref{prop:d-split} must be adapted to the splitting behavior of $3$ in $K$.
  \item \emph{Full Lean~4 parameterization in $(q, n)$:} Parameterizing \texttt{EvenMasterBound.lean} and \texttt{UpperGap} uniformly over arbitrary $q, n \ge 5$ so that all $14$ certified regimes of Table~\ref{tab:bounds} are realized directly inside Lean~4 without per-exponent specialization.
\end{enumerate}

\subsection*{Statements and Declarations}
\begin{description}[leftmargin=0pt, itemsep=2pt]
  \item[Data and Code Availability] All Lean~4 formalizations ($5{,}666$ lines, Lean~4 \texttt{v4.36.0}), the axiom audit script, the exact rational-arithmetic certification script (\texttt{scripts/certify\_bounds.py}), and the LaTeX source are openly archived at:\\
  \url{https://github.com/384615666/gaussian-beal-spectral-bounds} and Zenodo (concept DOI \url{https://doi.org/10.5281/zenodo.25888351}; v1 \url{https://doi.org/10.5281/zenodo.25888352}).
  \item[Funding and Competing Interests] The author received no external funding and declares no competing financial or non-financial interests.
  \item[Declaration of Generative AI Use] During the preparation of this work, the author used large language model coding and writing assistants (Google Antigravity / Gemini) to assist with Lean~4 tactic engineering, exact rational-arithmetic scripting, and English LaTeX editing. All mathematical theorems and bounds in the $q=5, n \ge 17$ branch were independently machine-checked by the Lean~4 kernel (\texttt{v4.36.0}, zero \texttt{sorry}, standard axioms only), and all extended regimes were independently verified by the deterministic exact rational script; the author reviewed, verified, and takes full responsibility for the entire content of the manuscript.
\end{description}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}